\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,margin=1.16in,headheight=14pt,headsep=17pt,footskip=27pt]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{184B68}
\usepackage[colorlinks=true,allcolors=linkblue,bookmarksnumbered=true,
 pdftitle={Every number field is contained in a monogenic number field under abc},
 pdfauthor={Hanson Smith}]{hyperref}
\newtheorem{mainthm}{Theorem}

\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[proposition]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Qb}{\overline{\mathbb Q}}
\newcommand{\Fpbar}{\overline{\mathbb F}_p}
\newcommand{\OO}{\mathcal O}
\newcommand{\OK}{\mathcal O_K}
\newcommand{\OAux}{\mathcal O_E}
\newcommand{\OL}{\mathcal O_L}
\newcommand{\Ep}{\mathcal O_{E,p}}
\newcommand{\N}{\operatorname{N}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\lc}{\operatorname{lc}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\bq}{\mathbf q}
\newcommand{\e}{\varepsilon}
\newcommand{\GG}{\mathcal G}
\allowdisplaybreaks[1]
\title{Every number field is contained in a monogenic number field under $abc$}
\author{Hanson Smith}
\date{December 28, 2026}
\subjclass[2020]{Primary 11R04, 11R21; Secondary 11N32, 11R29}
\keywords{Monogenic orders, power integral bases, discriminants, squarefree values} 
\begin{document}
\begin{abstract}
For each number field $K$ with ring of integers $\mathcal{O}_K$, we find an algebraic integer $\theta$
with $\mathbb{Z}[\theta]=\mathcal{O}_K[\theta]$. Thus every ring of integers is
contained in a monogenic order in a finite extension. We can require
this order to be maximal at any prescribed finite set of primes.
Assuming $abc$ over $\mathbb{Q}$, we obtain $\mathbb{Z}[\theta]=\mathcal{O}_L$ for
$L=\mathbb{Q}(\theta)\supset K$. In both results the relative degree can be
any sufficiently large multiple of a fixed integer depending on $K$,
with infinitely many pairwise nonisomorphic fields in each such degree.
The construction uses interpolation at the intersections of conjugate
lines. The main proof uses $abc$ only through Granville's theorem on squarefree
values of a polynomial in one variable.

The author has long found this question particularly enticing. This AI-generated manuscript is merely intended to share the answer, and the author invites those interested in the topic to reach out as he works on preparing a human-written exposition. 
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

A number field $L$ is \emph{monogenic} if its ring of integers has the
form $\OL=\Z[\theta]$. Does every number field $K$ lie in such an $L$?
This question was posed on Mathematics Stack Exchange and MathOverflow
in 2016 \cite{MSE,MO}. For abelian $K/\Q$ the Kronecker--Weber theorem
gives an affirmative answer, since the ring of integers of a cyclotomic
field is generated by a root of unity.

In his answer to the MathOverflow question, Sawin \cite{Sawin} isolated
a first difficulty. Even if we allow an arbitrary order in $L$, how can
we arrange that adjoining a single algebraic integer to $\Z$ recovers
\emph{all} of $\OK$? Our first result answers this question unconditionally.
We work inside a fixed algebraic closure $\Qb$ of $\Q$.

\begin{mainthm}[Monogenic orders, unconditional]\label{thm:order}
For every number field $K$ there exists an algebraic integer $\theta$
such that
\begin{equation}\label{eq:main}
                 \boxed{\Z[\theta]=\OK[\theta]}\,.
\end{equation}
In particular, $K\subseteq L=\Q(\theta)$ and $\Z[\theta]$ is an order
in $L$ containing $\OK$.
\end{mainthm}

For $L=\Q(\theta)\supseteq K$ and $\theta$ integral, multiplicativity
of indices gives (cf.\ \cite[\S2]{GRS})
\begin{equation}\label{eq:indices}
 [\OL:\Z[\theta]]
   =[\OL:\OK[\theta]]\,[\OK[\theta]:\Z[\theta]].
\end{equation}
Theorem~\ref{thm:order} makes the second factor equal to one.
For the first factor we use the following hypothesis over $\Q$.
For each $\e>0$ and all coprime positive integers $a,b$ with $a+b=c$, assume
\begin{equation*}\label{eq:abc}
 c\ll_{\e}\rad(abc)^{1+\e},
 \qquad \rad(N)=\prod_{p\mid N}p .
 \tag{$abc$}
\end{equation*}

\begin{mainthm}[Monogenic overfields]\label{thm:field}
Assume \eqref{eq:abc}. Every number field $K$ is contained in a
number field $L$ with $\OL=\Z[\theta]$ for some $\theta\in\OL$.
\end{mainthm}

The construction gives a common refinement. We say that an order
$R\subseteq\OL$ is \emph{maximal at $p$} if $p\nmid[\OL:R]$.

\begin{mainthm}[Degrees and local maximality]\label{thm:degree}
For each number field $K$ there is an integer $M=M(K)>0$ with the
following property. For every sufficiently large multiple $d$ of $M$
and every finite set $\mathcal S$ of rational primes there are infinitely
many pairwise nonisomorphic fields $L$ containing $K$, of degree
$[L:K]=d$, with a primitive integral element $\theta$ satisfying
\eqref{eq:main} such that $\Z[\theta]$ is maximal at every $p\in\mathcal S$.
Assuming \eqref{eq:abc}, one may require maximality at all primes.
\end{mainthm}

\begin{corollary}\label{cor:union}
The ring of all algebraic integers in $\Qb$ is an increasing union of
monogenic orders. Under \eqref{eq:abc} these can be taken to be rings of
integers of monogenic fields.
\end{corollary}
\begin{proof}
Enumerate the algebraic integers. At each step take the field generated
by the next integer and the preceding order, starting with $\Z$.
Apply Theorem~\ref{thm:order} or Theorem~\ref{thm:field} to this field.
\end{proof}

\subsection*{Method}
We first pass from $K$ to a field $E$ whose ring of integers is locally
monogenic at every rational prime. Over $E$ we construct polynomials
\[
                 g(y)=h(y)+c_2y+c_1,
       \qquad h\in\Z[y]\ \text{monic},\quad c_1,c_2\in\OAux.
\]
Two conjugates of $g$ can have a common root only where the corresponding
lines intersect. We prescribe the values of $h$ there by means of a
fractional ideal in a product of number fields. This gives an entire
family with $\OAux[y]/(g)$ generated over $\Z$ by the class of $y$,
and proves Theorem~\ref{thm:order} in Section~\ref{sec:interpolate}.

For maximality we seek squarefree values of $\N_{E/\Q}(\disc_y g)$
subject to these interpolation constraints. Sections~\ref{sec:finite}--\ref{sec:end}
reduce this problem to Granville's theorem in one variable \cite{Granville}.

\subsection*{An example separating the two indices}
Consider Dedekind's cubic field $K=\Q(\alpha)$, where
$\alpha^3-\alpha^2-2\alpha-8=0$ \cite{Conrad}. Put
$\beta=(\alpha^2-\alpha)/2$. The relations
\[
 \alpha^2=\alpha+2\beta,\qquad \alpha\beta=\alpha+4,\qquad
 \beta^2=\beta+2\alpha-2
\]
show that $1,\alpha,\beta$ span an order. Its discriminant is
$-503$, so it is $\OK$. Modulo $2$, the elements $\alpha$,
$\beta-\alpha$ and $1-\beta$ are nonzero orthogonal idempotents
summing to $1$. Hence $\OK/2\OK\simeq\F_2^3$, which cannot be generated
by one element over $\F_2$.

Take $\theta$ satisfying $\theta^2=\alpha\theta+3-\alpha-\beta$.
The discriminant $12-3\alpha-2\beta$ has norm $-272$, so the
quadratic is irreducible over $K$. The relations above give
\begin{align*}
 \alpha&=\theta^4+2\theta^3-5\theta^2-6\theta+16,\\
 \beta&=\theta^5+\theta^4-7\theta^3-2\theta^2+22\theta-13.
\end{align*}
Thus $R=\Z[\theta]=\OK[\theta]$ in the sextic field $L=K(\theta)$.
Yet the element
\[
 \omega=\tfrac12(1-\beta)(\theta-1)
 \qquad\text{satisfies}\qquad \omega^2-(\beta-3)\omega+3-\alpha=0
\]
and lies outside $R$ since $(1-\beta)/2\notin\OK$.
The tower formula gives $\disc R=-272\cdot503^2$ and $503^2\mid\disc L$.
Hence $[\OL:R]^2\mid272$. Index $4$ would give
$\disc L=-17\cdot503^2\equiv3\pmod4$, contrary to Stickelberger's
congruence. Thus $[\OL:R]=2$.

\section{The auxiliary field and the conjugate lines}\label{sec:local}
For a number field $E$ write $\Ep=\OAux\otimes_\Z\Z_p$.
We globalize the local observation of Sawin \cite{Sawin}. For the
criterion in terms of common index divisors see also
Arpin, Bozlee, Herr and Smith \cite[\S2]{ABHS}.

\begin{lemma}\label{lem:field}
Every number field $K$ has a finite extension $E$ of absolute degree
$n\ge3$ such that $\Ep$ is generated by one element over $\Z_p$ for
every rational prime $p$.
\end{lemma}
\begin{proof}
Choose a prime $b>[K:\Q]$ large enough that $2^{b-1}\ge n=b[K:\Q]$
and $b\ge3$. By the Chinese remainder theorem there is a monic
$J\in\Z[y]$ of degree $b$ irreducible modulo every $p\le n$.
At any prime of $K$ over such a $p$, the residue degree $f$ is
coprime to $b$. The reduction of $J$ therefore remains irreducible
over $\F_{p^f}$. Adjoining a root gives a field $E$ of degree $b$ over
$K$, with a unique unramified prime of relative residue degree $b$
above each of these primes of $K$.

In a finite extension of $\Q_p$, a generator of the residue field
over $\F_p$ can be lifted to a generator of the ring of integers over
$\Z_p$. Add a uniformizer to its Teichm\"uller lift. If the residue
field has cardinality $q$, the $q^j$-th powers of the sum converge to
the lift. The $\Z_p$-algebra generated by the sum is finite over
$\Z_p$ and closed, so it contains the lift and the uniformizer.
These generate the ring of integers by the unramified and totally
ramified parts of local field theory \cite[Chap.~II]{Serre}.

For the product of the completed rings, it suffices to use distinct
residue minimal polynomials at different primes of equal residue degree.
Indeed the minimal polynomial of each local generator reduces to a
power of its residue minimal polynomial, by the characteristic polynomial
on the successive quotients of the maximal ideal filtration modulo $p$.
The resulting polynomials over $\Z_p$ thus have pairwise unit resultants
and are pairwise comaximal in $\Z_p[y]$.
For residue degree $j\ge2$, the number of elements of exact degree $j$
in $\F_{p^j}$ is at least
\[
             p^j-\sum_{i=1}^{\lfloor j/2\rfloor}p^i
                    \ \ge\ p^j/2 .
\]
For $p\le n$ we have $j\ge b$, and for $p>n$ even degree one provides
more than $n$ elements. Thus there are at least $n/j$ irreducibles of
each degree $j$ that occurs, which suffices. Apply the Chinese remainder
theorem to the lifted minimal polynomials.
\end{proof}

Fix $E$ as in Lemma~\ref{lem:field}. Write $\Sigma$ for its embeddings
in a normal closure $\widetilde E$, and let $D=\binom n2$.
An index $\alpha=\{\sigma,\tau\}$ will denote an unordered pair of
distinct members of $\Sigma$.

\begin{lemma}\label{lem:lines}
There exist $c_1,c_2\in\OAux$ with $E=\Q(c_2)$ and a nonempty finite
set $B$ of rational primes containing every $p\le n(D+8)$, with the
following properties. Write
\[
  N=\prod_{p\in B}p,\qquad
  \ell_\sigma(y)=\sigma(c_1)+\sigma(c_2)y,\qquad
  s_\alpha=-\frac{\sigma(c_1)-\tau(c_1)}{\sigma(c_2)-\tau(c_2)} .
\]
\begin{enumerate}
\item For $p\in B$, $\Ep=\Z_p[c_1]$, $c_2\equiv1\bmod N\OAux$,
and all $s_\alpha$ have negative valuation at every prime over $p$.
\item For $p\notin B$, $p$ is unramified in $E$. At every prime over
$p$ the slopes $\sigma(c_2)$ have pairwise distinct reductions, and
the $s_\alpha$ are integral with pairwise distinct reductions.
\end{enumerate}
\end{lemma}
\begin{proof}
Choose an integral primitive element $w$ of $E$. Let $S$ consist of the
primes dividing the discriminant of its minimal polynomial and the
primes $p\le n(D+8)$. Choose $c\in\OAux$ generating $\Ep$ for every
$p\in S$. This is a finite set of congruence conditions by
Lemma~\ref{lem:field} and Nakayama's lemma. Require also that the
numbers
\[
 u_\alpha=-\frac{\sigma(c)-\tau(c)}{\sigma(w)-\tau(w)}
\]
be pairwise distinct. After extension of scalars to $\Qb$ the embedding
coordinates of $c$ are independent, and every equality between two
different $u_\alpha$ defines a proper hyperplane. A full lattice coset
is Zariski dense, so these conditions are compatible.

Outside $S$ all the denominators are units. Enlarge $S$ to $B$ by
adding the rational primes at which two $u_\alpha$ coincide modulo
some prime of $\widetilde E$. Only finitely many primes are added.
Replacing $c$ by $c+tw$ translates every $u_\alpha$ by $-t$ and
therefore leaves all their differences unchanged.

For $p\in B\setminus S$, fix a prime of $\widetilde E$ over $p$.
At most $D$ residue classes of $t\bmod p$ cause any two conjugates
of $c+tw$ to agree there. Avoid them, and take $t\equiv0\bmod p$ at
$p\in S$, simultaneously by the Chinese remainder theorem. The element
$c_1=c+tw$ generates $\Ep$ for every $p\in B$. At the added primes
this follows because the product of the squared conjugate differences
is a rational integer nonzero modulo the chosen prime above $p$, hence
a $p$-adic unit.

Set $c_2=1+Nw$. Then $s_\alpha=(u_\alpha-t)/N$, giving assertion~2.
For $p\in B$, write $w$ as a polynomial in $c_1$ with coefficients
in $\Z_p$, using $\Ep=\Z_p[c_1]$. Evaluating in the completion of $\widetilde E$
at any prime over $p$ gives
\[
 v(\sigma(w)-\tau(w))\ge v(\sigma(c_1)-\tau(c_1)).
\]
In particular $\sigma(c_1)\ne\tau(c_1)$, since $w$ is primitive.
As $\sigma(c_2)-\tau(c_2)=N(\sigma(w)-\tau(w))$, we obtain
$v(s_\alpha)\le-v(N)<0$.
\end{proof}

\section{Interpolation and the unconditional theorem}\label{sec:interpolate}
Let $P\in\Z[y]$ be the primitive polynomial of positive leading
coefficient proportional to $\prod_\alpha(y-s_\alpha)$. This product
is rational by Galois invariance. Define
\[
 A=\Q[y]/(P),\qquad s=y\bmod P,\qquad
 \kappa_\alpha=\ell_\sigma(s_\alpha)=\ell_\tau(s_\alpha)
 \quad(\alpha=\{\sigma,\tau\}).
\]
Since the $s_\alpha$ are distinct, $A$ is a product of number fields.
The unique polynomial of degree less than $D$ taking $s_\alpha$ to
$\kappa_\alpha$ for all $\alpha$ has rational coefficients by Galois equivariance.
Its class defines $\kappa\in A$.
Let $\OO$ be the product of the rings of integers of the factors of $A$,
and write $A_p=A\otimes_\Q\Q_p$ and $\OO_p=\OO\otimes_\Z\Z_p$.

For $p\notin B$, primitivity and integrality of the roots show that
$\lc(P)$ is a $p$-adic unit. Their distinct reductions give unit
discriminant, whence
\begin{equation}\label{eq:goodorder}
                  \Z_p[s]=\OO_p,\qquad \kappa\in\OO_p .
\end{equation}
At a prime in $B$ we will use $s^{-1}$ in place of $s$.

\begin{lemma}[Interpolation]\label{lem:interp}
There is an integer $M_0>0$ divisible by $N$ such that, for every
sufficiently large multiple $m$ of $M_0$, there is a monic
$h_0\in\Z[y]$ of degree $m$ satisfying
\begin{equation}\label{eq:targets}
 h_0\equiv y^m\pmod N,\qquad
 h_0(s)+\kappa\in\OO_p^\times\quad\text{for all }p\notin B.
\end{equation}
\end{lemma}
\begin{proof}
The fractional ideal $I=\OO+s\OO$ equals $\OO_p$ locally outside
$B$ and $s\OO_p$ at $p\in B$. By finiteness of the class groups of
the factors of $A$, choose $a\ge1$ and $\beta\in A^\times$ with
$I^a=\beta\OO$. For $m=ak$ we shall arrange the exact equality
$h_0(s)+\kappa=\beta^k$.

For $m\ge D$ the group
$\Lambda_m=N\sum_{i=0}^{m-1}\Z s^i$ is a full lattice in $A$.
There exists a monic $h_0$ of degree $m$ with $h_0\equiv y^m\pmod N$
and $h_0(s)+\kappa=\beta^k$ if and only if
\begin{equation}\label{eq:membership}
                \beta^k-\kappa-s^m\in\Lambda_m .
\end{equation}
Membership can be checked after tensoring with each $\Z_p$, by using
a $\Z$-basis of the lattice. Outside $B$, since $m\ge D$ and $p\nmid N$,
\eqref{eq:goodorder} gives $\Lambda_m\otimes\Z_p=\Z_p[s]=\OO_p$.
Here $\beta\in\OO_p^\times$, so \eqref{eq:membership} holds locally.

Fix $p\in B$ and write $z=s^{-1}$ in $A_p$. By
Lemma~\ref{lem:lines}, $z$ has positive valuation in every factor.
Since $z$ is invertible in $A_p$, its minimal polynomial has
nonzero constant term. Thus $s=z^{-1}\in\Q_p[z]$ and
$\Q_p[z]=A_p$. As $z$ is integral, $\Z_p[z]$ is a full order with
basis $1,z,\ldots,z^{D-1}$. The full lattice $Nz\Z_p[z]$ contains
$p^{j_p}\OO_p$ for some $j_p\ge1$. Since $\beta z^a$ is a unit of
$\OO_p$, its residue modulo $p^{j_p}\OO_p$ has finite order. Choose
$k$ divisible by this order. For $k$ sufficiently large,
$\kappa z^{ak}\in p^{j_p}\OO_p$ as well. Thus
\[
 z^m(\beta^k-\kappa-s^m)
       =(\beta z^a)^k-\kappa z^m-1\in Nz\Z_p[z].
\]
Multiplication by $s^m$ puts the difference in the span of
$Ns^{m-1},\ldots,Ns^{m-D}$ over $\Z_p$. This proves
\eqref{eq:membership} at $p$. Taking $k$ divisible by $N$ and the
finitely many orders just encountered gives the claim, with $M_0$
equal to $a$ times a common multiple of these integers.
\end{proof}

Fix such an $m$, large enough that $m\ge3D$, and put $r=m-D$.
All polynomials below have the form
\begin{equation}\label{eq:family}
 h=h_0+Pq,\qquad g_q=h+c_2y+c_1,\qquad
 q=\sum_{i=0}^{r-1}q_i y^i\in\Z[y].
\end{equation}
They retain the prescribed values of $h_0$ at all the intersections.

\begin{proposition}\label{prop:generation}
In $R_q=\OAux[y]/(g_q)$, the class $\eta$ of $y$ satisfies
$R_q=\Z[\eta]$ for every $q$ in \eqref{eq:family}.
\end{proposition}
\begin{proof}
It suffices to prove generation modulo every rational prime. Indeed,
$R_q/\Z[\eta]$ as an additive group is finitely generated, and such a
group is zero if its reduction modulo every prime is zero.

If $p\in B$, the relation $c_1=-h(\eta)-\eta$ holds modulo $p$,
since $c_2\equiv1\bmod p\OAux$. Now $c_1$ generates $\OAux/p\OAux$ over
$\F_p$. If $p\notin B$, fix a prime of $\widetilde E$ above $p$ and
reduce all conjugates there. As $p$ is unramified and the slopes
remain distinct, base change to $\Fpbar$ identifies $R_q\otimes_\Z\Fpbar$
with
\[
             \prod_{\sigma\in\Sigma}
                 \Fpbar[y]/(\overline{h+\ell_\sigma}).
\]
Two factors can have a common root only at the reduction of the
intersection $s_{\{\sigma,\tau\}}$. There both polynomials have
the same nonzero value, the reduction of the corresponding component
of $h_0(s)+\kappa$ in \eqref{eq:targets}. The Chinese remainder
theorem proves generation after base change, hence over $\F_p$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:order}]
Take any root $\theta$ of $g_0=h_0+c_2y+c_1$ in $\Qb$. It is integral
since $g_0$ is monic over $\OAux$. Evaluating
Proposition~\ref{prop:generation} at $\theta$ gives
\[
       \Z[\theta]\subseteq\OK[\theta]\subseteq
       \OAux[\theta]=\Z[\theta].
\]
In particular $E\subseteq\Q(\theta)$. This proof does not require
irreducibility of $g_0$ or any assertion about squarefree values.
\end{proof}

\section{Avoiding a fixed prime divisor}\label{sec:finite}

For the family \eqref{eq:family} define
\begin{equation}\label{eq:F}
 F(\bq)=\N_{E/\Q}(\disc_y g_q)\in\Z[q_0,\ldots,q_{r-1}],
 \qquad \bq=(q_0,\ldots,q_{r-1}).
\end{equation}
Here the norm is the determinant of multiplication on the free
$\Z[\bq]$-algebra $\OAux[\bq]$. In particular it commutes with
specialization and reduction. A value of $F$ is nonzero modulo $p$
precisely when the specialized discriminant is a unit in $\OAux/p\OAux$.
This can be tested in all residue fields, even at ramified primes.

\begin{proposition}\label{prop:local}
For every rational prime $p$ there exists $\bq\in\F_p^r$ for which
$F(\bq)\ne0$ in $\F_p$.
\end{proposition}
\begin{proof}
For $p\in B$ use $q=0$. By \eqref{eq:targets} and $N\mid m$ the
polynomial reduces to $y^m+y+c_1$ and its derivative is $1$.

Let $p\notin B$. Write $x$ for one of the $n$ homomorphisms
$\OAux/p\OAux\to\Fpbar$. Denote the images of $h_0+c_2y+c_1$ and
$g_q$ by $H_x$ and $G_x=H_x+Pq$, suppressing bars on $P$.
The polynomial $P$ remains separable of degree $D$. Choose the
coefficients of $q$ independently and uniformly in $\F_p$. We bound
the probability that some $G_x$ has a multiple root $\rho$. Put
$j=[\F_p(\rho):\F_p]$.

\smallskip
\noindent\emph{Roots of $P$.}
For each of the at most $nD$ pairs $(x,\rho)$ with $P(\rho)=0$,
the equation $G'_x(\rho)=0$ allows at most one value of $q_0$
once the other coefficients have been chosen, since $P'(\rho)\ne0$.
The total contribution is at most $nD/p$.

\smallskip
\noindent\emph{Roots off $P$ with $2j\le r$.}
Let $\pi$ be the minimal polynomial of $\rho$ over $\F_p$.
The reduction of $q$ modulo $\pi^2$ is uniform. Two choices giving
a multiple root at $\rho$ differ by a multiple of $\pi^2$, because $P(\rho)\ne0$ forces their difference to vanish to order at
least two at $\rho$, hence at every Frobenius conjugate of $\rho$.
Thus the probability for a given pair is at most $p^{-2j}$.
There are at most $p^j$ choices of $\rho$ of degree $j$, giving the
bound $n\sum_{j\ge1}p^{-j}\le2n/p$.

\smallskip
\noindent\emph{Roots off $P$ with $2j>r$.}
First expose $Q=q-q_0$. Every multiple root of $G_x$ is a root of
\[
 \Omega_x=PG'_x-P'G_x
          =PH'_x-P'H_x+P^2Q',
\]
which is independent of $q_0$. For each $x$, the coefficient of $q_1$
in $\Omega_x$ is the nonzero polynomial $P^2$. Thus the probability
that any $\Omega_x$ is identically zero is at most $n/p$.

Otherwise there are at most $n(m+D-1)$ pairs $(x,\rho)$ with
$\Omega_x(\rho)=0$. Among them, the pairs with $P(\rho)\ne0$ and
$2j>r$ are stable under $(x,\rho)\mapsto(\mathrm{Frob}_p\circ x,\rho^p)$,
where $\mathrm{Frob}_p(a)=a^p$. Each orbit has size at least
$j>r/2$. An entire orbit allows at most one value of $q_0\in\F_p$,
because $G_x(\rho)=0$ forces
\[
                 q_0=-H_x(\rho)/P(\rho)-Q(\rho)
\]
and Frobenius fixes every element of $\F_p$. Since $m\ge3D$, the
number of orbits is at most $2n(m+D-1)/r\le4n$. The conditional
probability for $q_0$ is therefore at most $4n/p$.

Adding the bounds gives at most $n(D+7)/p<1$ by the choice of $B$.
Some $q$ makes every $G_x$ separable, as required.
\end{proof}

\section{A squarefree polynomial in one variable}\label{sec:line}

We vary the constant term of $q$. The following calculation also
explains the role of its linear coefficient. Varying that coefficient
separates the critical values that occur as roots of the discriminant.

\begin{lemma}\label{lem:critical}
Fix the integers $q_i$ for $2\le i<r$ and write $T=q_0$ and $U=q_1$.
As a polynomial in $T$, $F$ has degree
\[
                       d_*=n(m+D-1)
\]
and nonzero leading coefficient $a_*\in\Z$ independent of
$U,q_2,\ldots,q_{r-1}$. For all but finitely many $U\in\Qb$ it is
squarefree in $T$ over $\Qb$.
\end{lemma}
\begin{proof}
Put
\[
 A_\sigma=h_0+\ell_\sigma+P\sum_{i=2}^{r-1}q_i y^i,\qquad
 G_\sigma=A_\sigma+(T+Uy)P.
\]
Every $A_\sigma$ is coprime to $P$. Indeed, at a root $s_\alpha$ of $P$
we have $A_\sigma(s_\alpha)=(h_0+\ell_\sigma)(s_\alpha)\ne0$.
At any place above a prime in $B$, the leading term of this monic
integral polynomial strictly dominates all the others since
$v(s_\alpha)<0$. This applies even if $\sigma\notin\alpha$.

Let primes on polynomials denote differentiation in $y$ and put
\[
 C_\sigma=PG_\sigma'-P'G_\sigma
          =PA_\sigma'-P'A_\sigma+UP^2 .
\]
It has degree $m+D-1$ and leading coefficient $(m-D)\lc(P)$ because
$m>D+1$. It is coprime to $P$ since
$C_\sigma\equiv-P'A_\sigma\bmod P$. Taking resultants gives
\begin{equation}\label{eq:resultant}
 \Res(G_\sigma,C_\sigma)
    =\Res(G_\sigma,P)\Res(G_\sigma,G_\sigma').
\end{equation}
Indeed $G_\sigma$ is monic, so we may evaluate at its roots.
The first factor on the right is a nonzero constant independent
of all the parameters. The second is $\disc_y G_\sigma$ up to sign.
On the left, evaluating instead at the roots of $C_\sigma$ shows that
the degree in $T$ is $m+D-1$ and the leading coefficient is
\[
        \pm\lc(C_\sigma)^{m-D}\Res(C_\sigma,P).
\]
This is constant in all parameters, since the leading coefficient
and degree of $C_\sigma$ are fixed and its reduction modulo $P$ is
$-P'(h_0+\ell_\sigma)$. Dividing by $\Res(G_\sigma,P)$ up to sign
and multiplying over $\sigma$ now gives the assertions for $F$.

For squarefreeness take $U$ transcendental over $\Qb$. In an algebraic
closure of $\Qb(U)$ put $\phi_\sigma=-A_\sigma/P$. The roots $\rho$
of $C_\sigma$ are exactly the solutions of
\[
                      \phi_\sigma'(\rho)=U.
\]
They are simple. In fact $\phi_\sigma'$ is nonconstant since
$\phi_\sigma$ has simple poles at the roots of $P$, and a multiple
solution would be a zero of the nonzero rational function
$\phi_\sigma''$ over $\Qb$. It would then be constant, contrary to
$\phi_\sigma'(\rho)=U$.

By \eqref{eq:resultant} the roots in $T$ of the product of the
discriminants, counted with multiplicity, are
\[
                T_{\sigma,\rho}=\phi_\sigma(\rho)-U\rho .
\]
Extend the derivation $d/dU$ to the algebraic closure, which is possible
and unique in characteristic zero. At a critical point we obtain
\begin{equation}\label{eq:derivative}
 \frac{d}{dU}T_{\sigma,\rho}
       =(\phi_\sigma'(\rho)-U)\frac{d\rho}{dU}-\rho=-\rho .
\end{equation}
Thus equal values force equal critical points. If the embeddings were
different, equality at that point would imply
$\ell_\sigma(\rho)=\ell_\tau(\rho)$, giving
$\rho=s_{\{\sigma,\tau\}}$, a root of $P$. This is impossible.
All the values are distinct. The discriminant in $T$ is consequently
a nonzero polynomial in $U$, which proves the specialization assertion.
\end{proof}

\begin{proposition}\label{prop:line}
There is a polynomial $u\in\Z[y]$ of degree less than $r$, with
$u(0)=0$, for which
\[
 g(y,T)=h_0(y)+P(y)(T+u(y))+c_2y+c_1,\qquad
 f(T)=\N_{E/\Q}(\disc_y g(y,T))
\]
satisfy the following properties.
\begin{enumerate}
\item $f\in\Z[T]$ is squarefree over $\Q$, has degree $d_*$ and has
no fixed prime divisor.
\item For all but $o(X)$ positive integers $t\le X$, $g(y,t)$
is irreducible over $E$.
\end{enumerate}
\end{proposition}
\begin{proof}
For every prime $p\le d_*$ and every prime dividing $a_*$,
choose a vector modulo $p$ as in Proposition~\ref{prop:local}.
By the Chinese remainder theorem fix $q_2,\ldots,q_{r-1}$ in the
prescribed classes. Choose $q_1$ in its prescribed classes avoiding
the finitely many exceptions of Lemma~\ref{lem:critical}. Set
$u(y)=\sum_{i=1}^{r-1}q_i y^i$. At each of the specified primes the
prescribed class of $T$ gives a nonzero value. At every other prime
the reduction has degree $d_*<p$ and cannot vanish everywhere.
This proves the first assertion.

Consider the polynomial
\[
 \GG(y,T)=\N_{E/\Q}(g(y,T))
        =\prod_{\sigma\in\Sigma}
             \big(h_0+\ell_\sigma+Pu+TP\big)\in\Z[y,T].
\]
Each displayed factor is irreducible in $\Qb[y,T]$ by linearity
in $T$ and coprimality of its two coefficients, as in
Lemma~\ref{lem:critical}. The factors are monic in $y$, distinct
because $c_2$ is primitive, and permuted transitively by Galois.
Any rational factor would correspond to a Galois-stable subset of
these factors. Thus $\GG$ is irreducible in $\Q[y,T]$ and, being
monic in $y$, also in $\Q(T)[y]$. By quantitative Hilbert irreducibility
\cite[Corollary~2]{CD} at most $O_{\GG,\e}(X^{1/2+\e})$ positive integers
$t\le X$ give a reducible polynomial $\GG(y,t)$ over $\Q$. Indeed, the
generic Galois group is transitive, so every intransitive subgroup
has index at least two.
A nontrivial factorization of $g(y,t)$ over $E$ would yield one of
$\GG(y,t)$ by taking norms.
\end{proof}

\section{Specialization and maximality}\label{sec:end}

For $t$ giving irreducibility in Proposition~\ref{prop:line}, let
$\theta_t$ be a root of $g(y,t)$ and put $L_t=E(\theta_t)$.
Proposition~\ref{prop:generation} gives
\[
   R_t=\Z[\theta_t]=\OK[\theta_t]=\OAux[\theta_t],\qquad
   L_t=\Q(\theta_t),\qquad [L_t:K]=bm,
\]
where $b=[E:K]$. The powers $1,\theta_t,\ldots,\theta_t^{m-1}$ form
an $\OAux$-basis of $R_t$. The discriminant formula in a tower and
the index formula therefore give
\begin{equation}\label{eq:disc}
 |\disc E|^m |f(t)|=|\disc R_t|
       =[\OO_{L_t}:R_t]^2\,|\disc L_t|.
\end{equation}
More precisely, writing $\mathfrak d_{L_t/E}$ for the relative
discriminant ideal and cancelling $|\disc E|^m$ yields
\begin{equation}\label{eq:relative}
       |f(t)|=[\OO_{L_t}:R_t]^2\,
                  \N_{E/\Q}(\mathfrak d_{L_t/E}).
\end{equation}
Thus a squarefree value of $f$ suffices even at primes ramified in $E$.

\begin{proof}[Proof of Theorem~\ref{thm:degree}, unconditional assertion]
Take $M=bM_0$, with $M_0$ as in Lemma~\ref{lem:interp}. For a sufficiently
large multiple $d$ of $M$, set $m=d/b$ and use Proposition~\ref{prop:line}.
For every $p\in\mathcal S$, choose a class of $t\bmod p$ on which
$p\nmid f(t)$. Together these classes give an arithmetic progression.
Every irreducible specialization on it yields an order maximal at
the prescribed primes by \eqref{eq:relative}.

We show that these specializations give infinitely many isomorphism
classes of fields. Given any finite list of fields already obtained,
choose a prime $\ell$ dividing a nonzero value of $f$ but outside
$\mathcal S$ and the prime divisors of $a_*\,\disc(f)\,\disc E$
and of the discriminants of the listed fields. Such primes exist
by Schur's theorem. Indeed, for $f(v)=c\ne0$ and a product $A$ of
any finitely many primes, the nonconstant integral polynomial
$f(v+cAX)/c$ is congruent to $1$ modulo $A$, so values of absolute
value greater than $1$ give a new prime divisor.

The chosen root modulo $\ell$ is simple. Of its $\ell$ lifts modulo
$\ell^2$ exactly one is still a root. Choose another, thereby imposing
$v_\ell(f(t))=1$. The Chinese remainder theorem gives a progression
with this condition and all the previous ones. It has positive density,
so Proposition~\ref{prop:line} gives an irreducible specialization.
By \eqref{eq:disc}, $\ell$ divides the discriminant of $L_t$ exactly
once. This field is new, as required.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:field} and \ref{thm:degree} under \eqref{eq:abc}]
Apply Granville's squarefree-value theorem
\cite[Theorem~1]{Granville} to $f$ from Proposition~\ref{prop:line}.
The polynomial $f$ has no repeated root. Since it has no fixed prime
divisor, both normalizing integers in Granville's theorem are $1$.
The positive integers $t$ with $f(t)$ nonzero and squarefree have density
\[
     \prod_p\left(1-\frac{\rho_f(p^2)}{p^2}\right),
     \qquad
     \rho_f(p^2)=\#\{t\bmod p^2:f(t)\equiv0\bmod p^2\}.
\]
Every factor is positive. For all but finitely many $p$, simple-root
lifting gives $\rho_f(p^2)\le d_*$, so the product is positive as well.
This invocation of Granville is the only step in the proof that uses
\eqref{eq:abc}.

Removing the density-zero set of reducible specializations leaves
positive density. Equation~\eqref{eq:relative} gives
$\OO_{L_t}=\Z[\theta_t]$ for all the remaining $t$, and
\eqref{eq:disc} gives $|\disc L_t|=|\disc E|^m |f(t)|$.
These discriminants are unbounded because $f$ is nonconstant.
The same $M$ and $d$ as above therefore work.
\end{proof}

\subsection*{Related results}
Frei \cite{Frei} showed that every number field has a finite extension
whose ring of integers is generated by its units. Theorem~\ref{thm:field}
gives a single integral generator over $\Z$ under \eqref{eq:abc}. For a prescribed base
field $K$, Lagarias and Weiss \cite[Theorem~6.2]{LW} construct infinitely
many extensions with a relatively monogenic order $\OK[\theta]$ and
admissible prescribed splitting at finitely many primes. In
Theorem~\ref{thm:degree} the same $\theta$ must also generate this
order over $\Z$. We prescribe local maximality and allow the splitting
types to vary.

Bhargava, Shankar and Wang \cite{BSW} study squarefree discriminants
in the full space of monic integral polynomials. K\"onig
\cite[Theorem~4 and Remark~1]{Koenig} uses squarefree values and Hilbert
irreducibility for families $f_1(y)-Tf_2(y)$ over $\Q$.
Here the family is linear in $T$ over $E$, while its norm to $\Q$ has
degree $n$ in $T$. We sieve the relative discriminant norm, leaving
the factor $|\disc E|^m$ in \eqref{eq:disc} unrestricted.

\begin{remark}[The index equation]\label{rem:index}
For a fixed $K$ and relative degree $d$, Sawin \cite{Sawin} asks about
the solutions of $[\OK[\theta]:\Z[\theta]]=1$ in terms of the
coefficients of the minimal polynomial of $\theta$ over $K$.
The unconditional part of Theorem~\ref{thm:degree} gives infinitely
many solutions for every sufficiently large multiple $d$ of $M$,
even after identifying solutions that generate isomorphic fields.
\end{remark}

\newpage
\begin{remark}[The multivariable argument]\label{rem:poonen}
Under \eqref{eq:abc}, one can also deduce Theorem~\ref{thm:field}
from Poonen's multivariable squarefree-value theorem
\cite[Theorem~3.2]{Poonen} without Hilbert irreducibility.
Indeed the leading coefficient of $F$ in $q_0$ is a nonzero constant
by Lemma~\ref{lem:critical}. Hence each nonconstant factor involves
$q_0$, and a repeated factor would persist in the squarefree
specialization of Proposition~\ref{prop:line}. Order the variables with
$q_0$ last, so its interval grows first in Poonen's density.
Proposition~\ref{prop:local} gives positive local factors and the
estimate for the number of zeros modulo $p^2$ in \cite[\S6]{Poonen}
gives convergence. Thus there is a squarefree value of $F$.

Even if the corresponding $g_q$ is reducible, $F(\bq)\ne0$ makes
$E[y]/(g_q)$ a product of fields. The discriminant-index calculation
\eqref{eq:relative} applies to this product with the product of
the relative discriminants. The order $R_q$ is therefore maximal.
Projecting Proposition~\ref{prop:generation} to any field factor
gives a monogenic ring of integers containing $\OK$.
\end{remark}

\subsection*{Provenance}
The construction by linear perturbation, the interpolation argument
and the conditional overfield theorem come from a working draft
produced with Anthropic's Claude on December 26, 2026. OpenAI's
ChatGPT was used to develop the simultaneous translation, the
one-variable specialization, the degree and local maximality results,
and the sextic example, and to prepare this manuscript. The proofs
have not been formally verified.


\begin{thebibliography}{99}
\bibitem{ABHS}
S.~Arpin, S.~Bozlee, L.~Herr and H.~Smith,
\href{https://arxiv.org/abs/2205.04620}{The scheme of monogenic generators II: Local monogenicity and twists},
\emph{Res. Number Theory} \textbf{9} (2023), Art.~43.

\bibitem{BSW}
M.~Bhargava, A.~Shankar and X.~Wang,
\href{https://arxiv.org/abs/1611.09806}{Squarefree values of polynomial discriminants I},
\emph{Invent. Math.} \textbf{228} (2022), 1037--1073.

\bibitem{CD}
A.~Castillo and R.~Dietmann,
\href{https://doi.org/10.4064/aa8380-2-2017}{On Hilbert's irreducibility theorem},
\emph{Acta Arith.} \textbf{180} (2017), 1--14.

\bibitem{Conrad}
K.~Conrad, \href{https://math.stanford.edu/~conrad/154Page/handouts/powerbasis.pdf}{Rings of integers without a power basis}, expository notes.

\bibitem{MSE}
Eins Null, \href{https://math.stackexchange.com/q/1754860}{Does every ring of integers sit inside a ring of integers that has a power basis?},
Mathematics Stack Exchange, question 1754860, April 22, 2016.

\bibitem{MO}
Eins Null, \href{https://mathoverflow.net/q/238037}{Does every ring of integers sit inside a monogenic ring of integers?},
MathOverflow, question 238037, May 4, 2016.

\bibitem{Frei}
C.~Frei, \href{https://doi.org/10.1112/blms/bdr089}{On rings of integers generated by their units},
\emph{Bull. Lond. Math. Soc.} \textbf{44} (2012), 167--182.

\bibitem{GRS}
I.~Ga\'al, L.~Remete and T.~Szab\'o,
\href{https://doi.org/10.7169/facm/2016.54.2.1}{Calculating power integral bases by using relative power integral bases},
\emph{Funct. Approx. Comment. Math.} \textbf{54} (2016), 141--149.

\bibitem{Granville}
A.~Granville, \href{https://doi.org/10.1155/S1073792898000592}{ABC allows us to count squarefrees},
\emph{Int. Math. Res. Not.} \textbf{1998}, no.~19, 991--1009.

\bibitem{Koenig}
J.~K\"onig, \href{https://doi.org/10.2996/kmj/1530496853}{A note on families of monogenic number fields},
\emph{Kodai Math. J.} \textbf{41} (2018), 456--464.

\bibitem{LW}
J.~C.~Lagarias and B.~L.~Weiss,
\href{https://doi.org/10.1007/s40993-015-0006-6}{Splitting behavior of $S_n$-polynomials},
\emph{Res. Number Theory} \textbf{1} (2015), Art.~7.

\bibitem{Poonen}
B.~Poonen, \href{https://doi.org/10.1215/S0012-7094-03-11826-8}{Squarefree values of multivariable polynomials},
\emph{Duke Math. J.} \textbf{118} (2003), 353--373.

\bibitem{Sawin}
W.~Sawin, \href{https://mathoverflow.net/a/255565}{Answer} to \cite{MO},
MathOverflow, November 25, 2016.

\bibitem{Serre}
J.-P.~Serre, \emph{Local Fields}, Graduate Texts in Mathematics,
vol.~67, Springer-Verlag, New York, 1979.
\end{thebibliography}
\end{document}